\documentclass[10pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amssymb,mathtools}
\usepackage{booktabs,tabularx,array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{tikz-cd}
\usepackage[hidelinks]{hyperref}
\usepackage[nameinlink,noabbrev,capitalise]{cleveref}
\usepackage{aliascnt}
\usepackage{xcolor}

\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}

\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\newaliascnt{criterion}{theorem}
\newtheorem{criterion}[criterion]{Criterion}
\aliascntresetthe{criterion}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{criterion}{Criterion}{Criteria}
\Crefname{criterion}{Criterion}{Criteria}

\newcommand{\Q}{\mathbf{Q}}
\newcommand{\Qbar}{\overline{\mathbf{Q}}}
\newcommand{\Qab}{\mathbf{Q}^{\mathrm{ab}}}
\newcommand{\F}{\mathbf{F}}
\newcommand{\GQ}{G_{\mathbf Q}}
\newcommand{\Fhat}{\widehat{F}_2}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Orb}{\operatorname{Orb}}
\newcommand{\core}{\operatorname{core}}

\newcommand{\ord}{\operatorname{ord}}

\title{Cyclotomic Galois Actions on Nonregular Dessins}
\author{Leila Schneps}
\address{Institut de Math\'ematiques de Jussieu--Paris Rive Gauche, CNRS, Sorbonne Universit\'e, 4 place Jussieu, 75005 Paris, France}
\email{Leila.Schneps@imj-prg.fr}
\author{Devendra Tiwari}
\address{Statistics and Mathematics Department
Indian Statistical Institute
Bangalore 560 059}
\email{devendra9.dev@gmail.com}
\date{November 2026}
\hypersetup{
  pdftitle={Cyclotomic Galois Actions on Nonregular Dessins},
  pdfauthor={Leila Schneps and Devendra Tiwari},
  pdfsubject={Galois actions, Belyi maps, and fields of moduli and definition},
  pdfkeywords={dessins d'enfants, Belyi maps, cyclotomic character, generalized Humbert curves, Galois descent, fields of moduli}
}

\begin{document}

\begin{abstract}
We study the absolute Galois action on dessins whose Belyi pairs are defined over finite abelian extensions of \(\Q\).  Although their orbits are cyclotomic, a degree-7 example shows that simultaneous powering of branch permutations need not realize the action.  For nonregular quotients of a cyclotomic Kummer--Humbert cover, we classify the seven degree-20 pairs arising from rank-two subgroups when \(\ell=5\), determining their genera, passports, exact fields of moduli and definition, and explicit equations.  For every odd prime \(\ell\ge5\), we describe the Galois orbit of a core-free quotient by a multiplier action on its defining subgroup and prove descent to the fixed field of the multiplier stabilizer.  At a specified tangential base point, we also compute the transport of labelled sheets and distinguish the arithmetic action on a descended fibre from the induced action on based cosets.  These results make a finite cyclotomic layer of the faithful dessin action explicit without asserting a choice-free graph operation.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Motivation and formulation of the problems}\label{subsec:motivation}

The absolute Galois group \(\GQ=\Gal(\Qbar/\Q)\) acts faithfully on isomorphism classes of dessins d'enfants through their Belyi pairs (see \cite{Schneps1994} for an introduction to the correspondence and its arithmetic aspects).  The motivating question is whether this arithmetic action becomes explicit in combinatorial or topological terms after restricting to Belyi pairs having models over finite abelian extensions of \(\Q\).  Three distinctions are useful from the outset.  First, the arithmetic object is the Belyi pair \(D=(X,\beta)\), not merely the curve \(X\).  Second, ``defined over \(\Qab\)'' refers to the field of definition of this pair and is unrelated to abelian monodromy.  Third, an unpointed connected dessin determines a conjugacy class of subgroups of the geometric fundamental group, so its sheets do not carry a canonical labelling.

\begin{definition}[Orbit problem]\label{def:orbit}
For a connected Belyi pair \(D=(X,\beta)\) having a model over a finite abelian extension of \(\Q\), determine the finite \(\GQ\)-set \(\Orb(D)\) explicitly.  In particular, determine its exact field of moduli and, when available, a direct combinatorial realization of the finite orbit action.
\end{definition}

\begin{definition}[Pointed-fibre problem]\label{def:fibre}
After fixing a rational or tangential base point, a geometric sheet above it, and a labelling convention, describe the Galois transport between the labelled fibres of a Belyi pair and its conjugates.  When the isomorphism class is fixed, determine descent data and the resulting action on the fibre of a descended model.  Distinguish this arithmetic action from the action on cosets obtained by re-pointing.
\end{definition}

For a dessin, elements of a generic fibre can be identified with edges after a path convention; below we sometimes call the oriented black-to-white edges \emph{flags}.  The more neutral word \emph{sheet} will be used when the covering-theoretic meaning is important.  If \(D^\sigma\not\simeq D\), Galois transports the sheets of \(D\) to those of a different dessin in the orbit.  A permutation of one fixed set appears only after a further identification or descent datum.  In particular, an abelian orbit of unpointed dessins need not imply an abelian arithmetic action on a fibre over a rational point.  We compute the pointed action for a specific tangential base point, not for arbitrary rational fibres.

The restriction to abelian fields should be viewed against the faithful action of \(\GQ\) on the set of all dessins.  Faithfulness is a statement about the totality of the resulting finite permutation representations: taken together, they separate elements of \(\GQ\), whereas a particular family will generally detect only a quotient.  In the present setting \Cref{prop:orbitfactor} shows that the action on isomorphism classes factors through a finite quotient of the cyclotomic character.  The point of the paper is therefore not to obtain a new structural description of \(\GQ\) itself, but to make this abelian layer of its faithful dessin action geometrically explicit on a nonregular family.  At the pointed fundamental-group level the action contains additional information, represented by the Ihara--Deligne correction \(f_\sigma\) in \eqref{eq:ihara}; this distinction motivates both the obstruction in \Cref{subsec:tree} and one of the questions in \Cref{sec:future}.

\subsection{Relation to earlier work and scope of the contribution}\label{subsec:literature}

The combinatorial description of coverings of the Riemann sphere by dessins, and the arithmetic questions it raises, are developed in \cite{Schneps1994}.  For finite-index subgroups of Hecke triangle groups, \cite{TiwariHecke} studies the associated bipartite ribbon graphs and their relation to tree diagrams and special polygons.  Here we ask a complementary question: how can the arithmetic action on a family of such covering data be described explicitly?  Three results from the literature are especially close to the two main theorems below.

First, Jones--Streit--Wolfart give a cyclotomic description of certain \emph{regular} dessins in terms of Wilson operations.  In their Theorem~2, a Galois-invariant family of regular dessins forming one Wilson orbit is shown to be defined over a subfield of a cyclotomic field, with the Galois orbit identified with the corresponding Wilson orbit and the minimal field of definition obtained as the fixed field of the Wilson stabilizer; their Theorem~3 gives the analogous statement for the two-parameter operations \(H_{i,j}\) \cite[Theorems~2--3]{JonesStreitWolfart}.  This is the closest arithmetic precedent for our construction.  The difference is that our dessins are generally nonregular: the cyclotomic multiplier acts first on the regular closure and then on the conjugacy class of the subgroup defining the quotient.  The stabilizer \(A_H\) in \Cref{thm:generalkummer} plays, for these quotients, the role played by the Wilson stabilizer in the regular setting.

Second, the geometry of the regular covers used here is classical.  Carocca--Gonz\'alez-Aguilera--Hidalgo--Rodr\'iguez define a generalized Humbert pair of type \(k\) as a curve \(S\) with an action of \((\mathbf Z/2\mathbf Z)^k\) such that the quotient has genus zero and \(k+1\) branch points of order two; Riemann--Hurwitz gives
\[
 g(S)=1+2^{k-2}(k-3).
\]
They also show that there are \(k(k+1)/2\) free subgroups isomorphic to \((\mathbf Z/2\mathbf Z)^{k-2}\), with hyperelliptic quotients of genus \(k-2\), and that two generalized Humbert groups of the same type acting on one curve are conjugate in its full automorphism group \cite[Proposition~2.10, Proposition~3.10]{CaroccaEtAl}.  For \(k=4\) this gives the ten free rank-two subgroups and their genus-two quotients that reappear in \Cref{subsec:quotgeom5}.  Our cover \(R_\ell\to\mathbf P^1_z\) is the special type-\(\ell-1\) member whose branch locus is the cyclotomic set \(\mu_\ell\), endowed with the additional order-\(\ell\) symmetry \(z\mapsto\zeta_\ell z\).  Thus the novelty is not the underlying generalized Humbert curve or these quotient curves themselves, but the arithmetic effect of this extra symmetry on specified nonregular quotient Belyi pairs.

Third, Doran et al. study the same hypercube/generalized-Humbert geometry from a different direction.  They identify the deck group of the hypercube Belyi cover as an elementary abelian group extended by a cyclic rotation \cite[Corollary~6]{DoranEtAl}, construct quotient curves from fixed-point-free subgroups attached to doubly-even codes \cite[\S4.3]{DoranEtAl}, and prove that the hypercube curve and those code quotients are definable over \(\Q\) \cite[Theorem~7, Proposition~12]{DoranEtAl}.  Our quotient subgroups are not restricted to doubly-even codes; more importantly, we retain the specified Belyi map and determine the exact cyclotomic Galois orbit, field of moduli, and descent datum of each core-free quotient.  In length five there is no two-dimensional doubly-even code, so the rank-two quotients classified in \Cref{thm:degree20main} lie outside that code-quotient construction.

For descent, Sijsling--Voight prove that a marked Belyi map descends to its field of moduli \cite[Theorem~1.10]{SijslingVoight}.  We use the same general principle of rigidification, but the descent in \Cref{thm:degree20main,thm:generalkummer} is established directly for the unmarked quotient Belyi pair by a uniquely determined cyclic transporter; this is necessary because the quotient pairs have nontrivial automorphisms.  The classical degree-7 pair of B\'etr\'ema--Zvonkin, used only as a warning against naive simultaneous powering, is recalled in \Cref{subsec:tree} \cite[pp.~53--54, Figure~8]{BetremaZvonkin}.

Taken together, these results locate the present contribution quite narrowly: the regular cyclotomic and generalized-Humbert structures are known, whereas the new object studied here is the arithmetic of their \emph{nonregular quotient Belyi pairs} under the multiplier action on quotient subgroups.

\subsection{Main theorems}\label{subsec:mainresults}

The paper has two principal results.  The first is a completely explicit degree-20 classification; the second isolates the general prime-indexed mechanism behind it.

\begin{theorem}[Explicit degree-20 classification]\label{thm:degree20main}
Let \(K=\Q(\zeta_5)\), let \(R\) be the smooth projective curve with function field
\[
K(z,w_1,w_2,w_3,w_4),\qquad
w_i^2=\frac{z-\zeta_5^i}{z-1},
\]
and let \(t=z^5\).  Let \(T\simeq(\mathbf Z/2\mathbf Z)^4\) be the elementary abelian deck group of \(R\to\mathbf P^1_z\).  For a rank-two subgroup \(H\le T\), write \(D_H=(R/H,t)\).  Then:
\begin{enumerate}[label=(\roman*)]
\item the 35 rank-two subgroups give exactly seven geometric isomorphism classes of Belyi pairs, forming one singleton Galois orbit and three two-element Galois orbits;
\item the singleton has exact field of moduli and definition \(\Q\), while the three two-element orbits have exact field of moduli and definition \(\Q(\sqrt5)\);
\item the seven classes have genera \(0,0,1,1,1,2,2\); their passports are respectively of the three forms
\[
(5^4,2^6 1^8,5^4),\qquad
(5^4,2^8 1^4,5^4),\qquad
(5^4,2^{10},5^4),
\]
and each quotient Belyi pair has automorphism group isomorphic to \((\mathbf Z/2\mathbf Z)^2\);
\item each class admits an explicit model over its exact field of definition, obtained by generators of the fixed field \(K(R)^H\);
\item at the tangential base point at infinity specified in \Cref{subsec:sheet5}, cyclotomic conjugation gives explicit transport of the labelled sheets; for the seven representatives chosen below, the stabilizers act by the same coset formula on the tangential fibres of the descended models.
\end{enumerate}
\end{theorem}

\begin{theorem}[Prime-indexed quotient transport and descent]\label{thm:generalkummer}
Let \(\ell\ge5\) be an odd prime, \(K_\ell=\Q(\zeta_\ell)\), and let \(R_\ell\to\mathbf P^1_t\) be the regular Belyi cover obtained from
\[
K_\ell(z,w_1,\ldots,w_{\ell-1}),\qquad
w_i^2=\frac{z-\zeta_\ell^i}{z-1},\qquad t=z^\ell.
\]
Its elementary abelian subgroup is
\[
T_\ell\simeq \F_2^\ell/\langle(1,\ldots,1)\rangle,
\]
and the full deck group is \(G_\ell=T_\ell\rtimes\langle\rho\rangle\), where \(\rho\) has order \(\ell\) and acts by the shift \(S(e_i)=e_{i-1}\), with indices modulo \(\ell\).  Write \(D_H=(R_\ell/H,t)\).  For \(k\in(\mathbf Z/\ell\mathbf Z)^\times\), put \(\mu_k(e_i)=e_{ki}\).  If \(0\ne H\le T_\ell\) is core-free in \(G_\ell\) and
\[
A_H=\{k\in(\mathbf Z/\ell\mathbf Z)^\times:\mu_k(H)=S^b(H)\text{ for some }b\in\mathbf Z/\ell\mathbf Z\},
\]
then \(A_H\) is a subgroup and, for \(\sigma(\zeta_\ell)=\zeta_\ell^k\),
\begin{equation}\label{eq:generaltransport}
D_H^\sigma\simeq D_{\mu_k(H)}.
\end{equation}
Moreover
\begin{equation}\label{eq:mainfield}
M(D_H)=K_\ell^{A_H},\qquad
|\Orb(D_H)|=\frac{\ell-1}{|A_H|},
\end{equation}
and \(D_H\) descends to its field of moduli.  At the tangential base point at infinity specified in \Cref{subsec:sheet5}, the same semilinear maps give an explicit transport of labelled sheets.  For \(k\in A_H\), the cyclic transporter gives the arithmetic action on the fibre of the descended model, as well as a re-pointed coset action; both are compatible with multiplication in \(A_H\) (see \Cref{subsec:maintheorem}).
\end{theorem}

\subsection{Proof strategy and organization}\label{subsec:ideas}

The input preceding the two main theorems is deliberately modest.  \Cref{prop:orbitfactor} gives the general orbit-factorization statement for dessins with an abelian field of definition; \Cref{prop:degree7} shows that the resulting cyclotomic quotient need not act by simultaneous powering; and \Cref{lem:closure} is the regular-closure rigidity used repeatedly below.

The proof of \Cref{thm:degree20main} occupies \Cref{sec:degree20}.  The geometric tower and its inertia are described first.  Irreducibility of the \(\F_2[C_5]\)-module makes every rank-two subgroup core-free, so \Cref{lem:closure} converts isomorphism of quotient covers into cyclic conjugacy of subgroups.  The multiplier action then gives the four arithmetic orbits and their exact fields.  Fixed-field generators obtained from \(H^\perp\) produce the explicit models, and the same semilinear maps give the pointed sheet transport.

\Cref{sec:prime} abstracts this mechanism.  For a core-free \(H\), the multiplier stabilizer \(A_H\) is the stabilizer of the cyclic class of \(H\).  A unique exponent \(b(k)\) transports \(\mu_k(H)\) back to \(H\); the relation \(b(kh)=b(k)+kb(h)\) is exactly the cocycle relation needed for Weil descent, proving \Cref{thm:generalkummer}.  The rank-two \(\ell=7\) calculation then illustrates the general theorem.

From the viewpoint of the absolute Galois group, \Cref{thm:degree20main,thm:generalkummer} should therefore be read as an explicit geometric realization of finite cyclotomic quotients of the dessin action, not as new nonabelian quotients of \(\GQ\).  The multiplier \(k=\chi_\ell(\sigma)\), the transport \(H\mapsto\mu_k(H)\), and the stabilizer \(A_H\) make the corresponding finite quotient representation visible in the geometry of the Kummer--Humbert cover.  By contrast, \Cref{prop:degree7} shows that the fundamental-group realization of even an abelian orbit need not be recovered from the cyclotomic exponent by simultaneous powering alone.

The article therefore solves the orbit problem and the pointed-fibre problem for this Kummer--Humbert family in the stated sense.  It does not prove an intrinsic graph surgery, an explicit degree-11 generalized-Paley quotient model, or an effective general computation of the nonabelian Ihara correction; these genuinely separate directions are recorded in \Cref{sec:future}.

\section{Preliminaries}\label{sec:prelim}

\subsection{Dessins, pointing, and sheets}\label{subsec:pointing}

Let
\[
U=\mathbf P^1_{\Q}\setminus\{0,1,\infty\}.
\]
A connected dessin can be represented equivalently by a connected Belyi pair, a connected finite \(\acute{e}\)tale cover of \(U_{\Qbar}\), a transitive permutation triple
\[
(\sigma_0,\sigma_1,\sigma_\infty),\qquad \sigma_0\sigma_1\sigma_\infty=1,
\]
or a conjugacy class of open subgroups of
\[
\Fhat=\pi_1^{\acute{e}t}(U_{\Qbar},\bar u).
\]
Choose a geometric base point \(\bar u\) above \(u\in U\).  If \(\bar p\) is a sheet above \(\bar u\), the pointed cover determines an actual subgroup
\[
H=\beta_*\pi_1^{\acute{e}t}(X^\circ,\bar p)\le\Fhat,
\]
and the fibre is identified with \(\Fhat/H\).  Forgetting \(\bar p\) replaces \(H\) by its conjugacy class.  Thus the statement that ``sheets are cosets'' is pointed.  With the customary path along \((0,1)\), these sheets correspond to the dessin edges oriented from black to white.

For arithmetic purposes one may use a rational base point or a tangential base point such as \(\overrightarrow{01}\).  Tangential base points are especially natural for \(U\), but they should not be confused with the separate choice of a sheet in a particular finite cover.  Both choices control inner-conjugacy ambiguities at different levels.  For the regular covers below we regard the deck group as a group of function-field automorphisms, with composition from right to left.  If \(j\) is an embedding representing a geometric sheet of the regular cover, we label the sheets of the quotient by the left cosets \(gH\), represented by \(j\circ g|_{L^H}\), where \(L\) is the function field of the regular cover.  This convention will be used in the pointed formulas.

\subsection{The arithmetic fundamental group}\label{subsec:arithmeticpi1}

SGA~1 gives the exact sequence
\begin{equation}\label{eq:fundseq}
1\longrightarrow \Fhat\longrightarrow
\pi_1^{\acute{e}t}(U,\bar u)\longrightarrow\GQ\longrightarrow1.
\end{equation}
It induces a canonical outer action of \(\GQ\) on \(\Fhat\).  After a compatible normalization, the action on standard generators \(x,y\) around \(0,1\) has the Ihara--Deligne form
\begin{equation}\label{eq:ihara}
\alpha_\sigma(x)=x^{\chi(\sigma)},\qquad
\alpha_\sigma(y)=f_\sigma^{-1}y^{\chi(\sigma)}f_\sigma,
\end{equation}
where \(\chi:\GQ\to\widehat{\mathbf Z}^{\times}\) is the cyclotomic character and \(f_\sigma\in\Fhat\) depends on the normalization; see \cite{Ihara,Deligne,SGA1}.  The element \(f_\sigma\) is the basic warning against identifying a cyclotomic Galois action with simultaneous powering in complete generality.  This outer action must also be distinguished from the arithmetic action on the fibre of a particular model.  The latter depends on the base point and the descent data, and may contain a further translation arising from the choice of sheet.

\subsection{Fields of moduli and orbit factorization}\label{subsec:fom}

For an unpointed dessin \(D\), let
\[
S_D=\{\sigma\in\GQ:D^\sigma\simeq D\}.
\]
Its field of moduli is \(M(D)=\Qbar^{S_D}\).  It is contained in every field of definition.  For an arbitrary unmarked cover it need not itself be a field of definition; this is a genuine descent problem \cite{DebesDouai}.  Marking removes the obstruction in important settings; see \cite[Theorems~1.8, 1.10]{SijslingVoight}.

\begin{proposition}[Elementary orbit factorization]\label{prop:orbitfactor}
Let \(D\) admit a model over a finite abelian extension \(K/\Q\).  Then \(M(D)/\Q\) is finite abelian, \(M(D)\subseteq K\), and the action on \(\Orb(D)\) factors through \(\Gal(M(D)/\Q)\).  If \(N=f(M(D))\) is its conductor, then
\[
\Gal(M(D)/\Q)\simeq (\mathbf Z/N\mathbf Z)^\times/C
\]
for the subgroup corresponding to \(M(D)\subseteq\Q(\zeta_N)\).  Conversely, if the finite permutation image on \(\Orb(D)\) is abelian, then \(M(D)\subset\Qab\).
\end{proposition}

\begin{proof}
Since \(D\) has a model over \(K\), \(G_K\subseteq S_D\).  The quotient \(\GQ/G_K\simeq\Gal(K/\Q)\) is abelian, so the image \(S_D/G_K\) is normal.  Hence \(S_D\triangleleft\GQ\), and its fixed field is a finite abelian subextension of \(K/\Q\).  Moreover \(\Orb(D)\simeq\GQ/S_D\simeq\Gal(M(D)/\Q)\).  Kronecker--Weber gives the conductor statement.  Conversely, an abelian transitive permutation image has normal point stabilizer containing the commutator subgroup, so \(\GQ/S_D\) is finite abelian and its fixed field lies in \(\Qab\).
\end{proof}

\begin{remark}\label{rem:conductor}
The proposition is a standard structural reduction, not a novelty claim.  It gives the exact conductor of an individual finite orbit but neither a useful universal conductor for all dessins over \(\Qab\) nor a combinatorial operation realizing the action.
\end{remark}

\subsection{Wilson operations and quotient transport}\label{subsec:quotienttransport}

For a regular dessin represented by \((G,x,y)\), Wilson's operation replaces \((x,y)\) by \((x^j,y^j)\) when the relevant coprimality hypotheses hold.  Jones--Streit--Wolfart identify circumstances in which such operations realize cyclotomic Galois conjugation \cite{JonesStreitWolfart}.  Passing to a nonregular quotient adds another datum: the subgroup defining the quotient must itself be transported.

Let \(R\to\mathbf P^1\) be a regular Belyi cover with deck group \(G\), and let \(H\le G\).  Write \(D_H=R/H\) with its induced Belyi map.  For \(\sigma\in\GQ\),
\begin{equation}\label{eq:formaltransport}
(D_H)^\sigma\simeq R^\sigma/H^\sigma.
\end{equation}
If a chosen semilinear identification \(\kappa_\sigma:R^\sigma\to R\) induces \(\theta_\sigma\in\Aut(G)\), then
\begin{equation}\label{eq:transport}
(D_H)^\sigma\simeq D_{\theta_\sigma(H)}.
\end{equation}
We call this \emph{quotient transport}.

\begin{lemma}[Regular-closure lifting]\label{lem:closure}
Let \(R\to\mathbf P^1\) be a connected regular cover over an algebraically closed field of characteristic zero, with deck group \(G\), and let \(H,H'\le G\) be core-free.  Then \(R/H\to\mathbf P^1\) and \(R/H'\to\mathbf P^1\) are isomorphic over \(\mathbf P^1\) if and only if \(H,H'\) are conjugate in \(G\).
\end{lemma}

\begin{proof}
The forward implication is the only point.  Since \(\core_G(H)=1\), the normal closure of \(k(R)^H/k(\mathbf P^1)\) is \(k(R)/k(\mathbf P^1)\), and similarly for \(H'\).  An isomorphism of the intermediate extensions extends to an isomorphism of their normal closures.  After identifying both normal closures with \(k(R)\), this is an element of \(G=\Aut_{k(\mathbf P^1)}k(R)\), which conjugates \(H\) to \(H'\).  The reverse implication is immediate.
\end{proof}

\subsection{A corrected finite formulation of the nonabelian correction}\label{subsec:finitecriterion}

For an arbitrary finite quotient one must be careful: Galois may transport the kernel of the quotient rather than preserve it.

\begin{criterion}[Finite correction criterion]\label{crit:finitecorrection}
Let \(N\triangleleft\Fhat\) be open, \(p:\Fhat\twoheadrightarrow G=\Fhat/N\), and let \(x,y\in G\) be the images of the standard generators.  Fix a representative \(\alpha_\sigma\) as in \eqref{eq:ihara}, and a transitive permutation representation \(r\) of \(G\), for instance the action on \(G/H\).  Use the pullback convention for transport, namely \(r\circ p\circ\alpha_\sigma\) (transporting subgroups forward by \(\alpha_\sigma\) instead uses its inverse).  Writing \(\bar f_\sigma=p(f_\sigma)\), the transported permutations are
\[
\bigl(r(x^{\chi(\sigma)}),\ r(\bar f_\sigma^{-1}y^{\chi(\sigma)}\bar f_\sigma)\bigr).
\]
Simultaneous powering gives the same unpointed dessin if and only if this pair is simultaneously conjugate in the symmetric group on the sheet set to
\[
\bigl(r(x^{\chi(\sigma)}),\ r(y^{\chi(\sigma)})\bigr).
\]
If \(\alpha_\sigma(N)=N\), the formula is computed using the induced automorphism of \(G\).  Otherwise the quotient for \(p\circ\alpha_\sigma\) is \(G'=\Fhat/\alpha_\sigma^{-1}(N)\), with the isomorphism \(G'\xrightarrow{\sim}G\) induced by \(\alpha_\sigma\).
\end{criterion}

Indeed, the formula follows by applying \(r\circ p\) to \eqref{eq:ihara}, and simultaneous conjugacy is exactly the isomorphism criterion for transitive permutation pairs.  In the second case, the images in \(G'\) of the two standard generators map to \(x^{\chi(\sigma)}\) and \(\bar f_\sigma^{-1}y^{\chi(\sigma)}\bar f_\sigma\), respectively.  If \(r\) is the coset representation for \(H\le G\), the corresponding subgroup of \(G'\) is the inverse image of \(H\) under this isomorphism.  Thus the transported quotient and subgroup must both be retained; an identification of abstract finite groups alone is not a comparison of nonregular dessins.  Finite Grothendieck--Teichm\"uller constructions provide one framework for organizing such finite approximations \cite{Guillot}.

\section{Obstructions and test cases}\label{sec:tests}

\subsection{A quadratic plane-tree example: failure of simultaneous powering}\label{subsec:tree}

B\'etr\'ema--Zvonkin consider
\begin{equation}\label{eq:BZ}
F_a(x)=x^3(x^2-2x+a)^2,\qquad 49a^2-476a+400=0,
\end{equation}
with
\[
a=\frac{34\pm6\sqrt{21}}7.
\]
After normalizing the nonzero critical value, the resulting two nonisomorphic Belyi polynomials have passport
\[
(3,2,2),\qquad (2,2,1,1,1),\qquad (7),
\]
and are exchanged by \(\Gal(\Q(\sqrt{21})/\Q)\) \cite[pp.~53--54]{BetremaZvonkin}.

\begin{proposition}[Failure of simultaneous powering]\label{prop:degree7}
Fix a 7-cycle for \(\sigma_\infty\).  There are exactly two simultaneous-conjugacy classes of transitive triples of the above cycle types.  For every \(j\in(\mathbf Z/42\mathbf Z)^\times\), simultaneous powering
\[
(\sigma_0,\sigma_1)\longmapsto(\sigma_0^j,\sigma_1^j)
\]
fixes each class, whereas the nontrivial Galois element exchanges the two B\'etr\'ema--Zvonkin trees.
\end{proposition}

\begin{proof}
With \(\sigma_\infty\) fixed, exact enumeration gives 14 labelled triples satisfying the product and cycle-type conditions.  Its centralizer \(\langle\sigma_\infty\rangle\) divides these into two classes.  For each of the twelve units modulo 42, reduction of the powered pair to simultaneous-conjugacy class returns the original class.  The arithmetic exchange follows from the two conjugate coefficients in \eqref{eq:BZ}.
\end{proof}

This example should not be interpreted as producing a new nonabelian quotient of \(\GQ\): the orbit itself is quadratic and hence abelian.  It does show, however, that the realization of an abelian orbit inside the outer action on \(\Fhat\) can require more than the cyclotomic exponent acting by simultaneous powers.  In this limited but useful sense, an abelian dessin orbit can still reflect the richer nonabelian structure of the fundamental-group action.

Thus cyclotomic factorization alone does not imply a Wilson-type simultaneous-powering rule.  The two drawn trees can be related visually by moving a terminal branch, but that observation is made only after the two classes are known.  A genuine surgery theorem would require a local operation defined intrinsically before enumeration; no such family theorem is claimed here.

\subsection{Comparison with generalized Paley dessins}\label{subsec:paley}

For \(p\equiv1\pmod{10}\), generalized Paley regular dessins provide a useful comparison for the passage from regular to nonregular dessins.  Their regular Galois orbits are established in \cite[\S11]{JonesMacaj}, building on Wilson-operation results.  Taking the complement \(H=\langle s\rangle\) in \(G=\F_p\rtimes\langle s\rangle\), \(\ord(s)=10\), suggests a nonregular quotient orbit governed by the cyclotomic action on the complement.  For \(p=11\), finite permutation calculations give a degree-11 nonregular quotient with monodromy group of order 110 and trivial dessin automorphism group.

\begin{remark}[Incomplete comparison example]\label{rem:paley-incomplete}
An explicit degree-11 Belyi equation and a complete intrinsic arithmetic identification of this quotient have not been constructed here.  The Paley example is therefore used only as motivation and comparison, not as a theorem.  Sections~\ref{sec:degree20}--\ref{sec:prime} implement the same regular-to-nonregular mechanism in a family where the regular cover, subgroup transport, descent, and pointed fibre maps are explicit.
\end{remark}

\section{The cyclotomic Humbert cover and its degree-20 quotients}\label{sec:degree20}

This section proves \Cref{thm:degree20main}.  The argument has three steps.  We first describe the regular degree-80 cover as a cyclic extension of a classical Humbert cover and read the geometry of a quotient \(D_H\) directly from the inertia elements contained in \(H\).  We then use the cyclotomic multiplier \(i\mapsto ki\) to determine the Galois orbits and fields of moduli of the seven cyclic classes of two-planes.  Finally, Kummer characters provide generators for the fixed fields and hence explicit models; the same semilinear maps give the pointed transport on the generic fibre.

\subsection{The geometric tower}\label{subsec:cover5}

Let \(K=\Q(\zeta)\), \(\zeta=\zeta_5\), and let
\begin{equation}\label{eq:L5}
L=K(z,w_1,w_2,w_3,w_4),\qquad
w_i^2=\frac{z-\zeta^i}{z-1}.
\end{equation}
Let \(R\) be the smooth projective curve with function field \(L\), and set
\[
t=z^5.
\]
The construction has the geometric tower
\[
\begin{tikzcd}[column sep=large]
R \arrow[r] \arrow[dr] & D_H=R/H \arrow[d] \\
& \mathbf P^1_z \arrow[d,"t=z^5"]\\
& \mathbf P^1_t .
\end{tikzcd}
\]
The cover \(R\to\mathbf P^1_z\) is an elementary-2 Kummer cover.  The classes in \eqref{eq:L5} are independent, and the sign changes of the \(w_i\) form
\[
T\simeq\F_2^4.
\]
Write \(e_i\) for the sign change of \(w_i\), and put
\[
e_0=e_1+e_2+e_3+e_4.
\]
The cover is branched exactly at \(z=\zeta^i\), \(i\in\mathbf Z/5\mathbf Z\), with inertia generated by \(e_i\).  In particular, every nontrivial stabilizer in \(T\) is generated by one of these five inertia elements.

Define
\begin{equation}\label{eq:rho5}
\rho(z)=\zeta z,\qquad
\rho(w_i)=\frac{w_{i-1}}{w_4},\qquad w_0=1,
\end{equation}
where indices are read modulo five.  Then \(\rho^5=1\), and conjugation cyclically permutes the five inertia elements.  Consequently
\[
G=T\rtimes\langle\rho\rangle
\]
acts on \(L/K(t)\).  Since
\[
[L:K(t)]=5\cdot2^4=80=|G|,
\]
this is the full deck group of the regular Belyi cover \(R\to\mathbf P^1_t\).  Its branch-cycle type at \((0,1,\infty)\) is
\[
(5,2,5),
\]
and Riemann--Hurwitz gives \(g(R)=5\).

Postcomposing by \(\lambda(t)=t/(t-1)\), which swaps \(1\) and \(\infty\), changes this ordering to \((5,5,2)\); in this normalization the cover lies in the hypercube/generalized-Humbert construction of \cite{DoranEtAl}.  The distinction is only the labelled target coordinate, but it matters when discussing a specified Belyi pair.

For \(k\in(\mathbf Z/5\mathbf Z)^\times\), define the semilinear map
\begin{equation}\label{eq:kappa5}
\kappa_k(\zeta)=\zeta^k,\qquad \kappa_k(z)=z,\qquad \kappa_k(w_i)=w_{ki}.
\end{equation}
It induces
\begin{equation}\label{eq:mu5}
\mu_k(e_i)=e_{ki},\qquad \kappa_k\rho\kappa_k^{-1}=\rho^k.
\end{equation}
Thus cyclotomic conjugation acts on the branch configuration and on the elementary abelian deck group by the explicit multiplier \(i\mapsto ki\).  We write \(\theta_k(g)=\kappa_k g\kappa_k^{-1}\) for the resulting automorphism of \(G\); in particular \(\theta_k|_T=\mu_k\) and \(\theta_k(\rho)=\rho^k\).

\subsection{Quotient geometry before arithmetic}\label{subsec:quotgeom5}

Let \(H\le T\) be a two-dimensional subspace.  Then \(D_H=R/H\) maps to \(\mathbf P^1_z\) with degree four.  Set
\[
r(H)=\#\{i\in\mathbf Z/5\mathbf Z:e_i\in H\}.
\]
At \(z=\zeta^i\), the quotient cover \(D_H\to\mathbf P^1_z\) is ramified exactly when \(e_i\notin H\).  Therefore Riemann--Hurwitz gives
\begin{equation}\label{eq:g5}
g(D_H)=2-r(H).
\end{equation}
For the composite Belyi map \(D_H\to\mathbf P^1_t\), the passport is
\begin{equation}\label{eq:passport5}
\bigl(5^4,\;2^{2(5-r(H))}1^{4r(H)},\;5^4\bigr).
\end{equation}
Moreover, \(H\) acts freely on \(R\) precisely when \(r(H)=0\), since the only nontrivial point stabilizers in \(T\) are the five inertia groups.  Hence the ten free rank-two subgroups of the classical Humbert group appearing in \cite[Proposition~2.10]{CaroccaEtAl} are exactly the ten planes with \(r=0\).  They form the two cyclic classes represented below by \(D_6,D_7\); their underlying genus-two quotient curves are precisely of the kind already obtained in the Humbert quotient theory of \cite[Proposition~2.10]{CaroccaEtAl}.

The \(C_5\)-module \(T\) is irreducible over \(\F_2\), because \(\Phi_5(x)=x^4+x^3+x^2+x+1\) is irreducible over \(\F_2\).  Consequently every nonzero proper \(H<T\) is core-free in \(G\): the core is a \(C_5\)-stable subspace contained in \(H\), hence is zero.  In particular \(R\to\mathbf P^1_t\) is the full regular closure of each \(D_H\to\mathbf P^1_t\).

\subsection{Arithmetic classification}\label{subsec:class5}

By core-freeness and \Cref{lem:closure}, the isomorphism class of \(D_H\) is determined by the cyclic \(C_5\)-orbit of \(H\).  The arithmetic problem is therefore reduced to the action of the multiplier group \((\mathbf Z/5\mathbf Z)^\times\) on these cyclic classes.

There are \(\binom{4}{2}_2=35\) two-planes in \(T\).  Since no plane is \(C_5\)-stable, cyclic conjugation has orbits of size five and gives seven geometric classes.  The following representatives will be used.

\begin{center}
\small
\begin{tabular}{c l c c c c}
\toprule
Pair & generators of \(H_i\) & \(r\) & genus & \(\mu_2\)-image & multiplier stabilizer \\
\midrule
\(D_1\) & \(e_1,e_4\) & 2 & 0 & \(D_2\) & \(\{1,4\}\)\\
\(D_2\) & \(e_2,e_3\) & 2 & 0 & \(D_1\) & \(\{1,4\}\)\\
\(D_3\) & \(e_1+e_2,e_3+e_4\) & 1 & 1 & \(D_4\) & \(\{1,4\}\)\\
\(D_4\) & \(e_1+e_3,e_2+e_4\) & 1 & 1 & \(D_3\) & \(\{1,4\}\)\\
\(D_5\) & \(e_2+e_3,e_1+e_4\) & 1 & 1 & \(D_5\) & \(\{1,2,3,4\}\)\\
\(D_6\) & \(e_2+e_3,e_1+e_2+e_4\) & 0 & 2 & \(D_7\) & \(\{1,4\}\)\\
\(D_7\) & \(e_1+e_2+e_3,e_1+e_4\) & 0 & 2 & \(D_6\) & \(\{1,4\}\)\\
\bottomrule
\end{tabular}
\end{center}

Here the stabilizer is taken in \((\mathbf Z/5\mathbf Z)^\times\) after passing to the cyclic conjugacy class.  For these chosen representatives the displayed actions are even simpler: \(\mu_2\) sends \(H_1,H_3,H_6\) directly to \(H_2,H_4,H_7\), respectively, and fixes \(H_5\); \(\mu_4\) fixes each \(H_i\) directly.

\paragraph{Proof of \Cref{thm:degree20main}, parts (i)--(iii).}
Every \(H_i\) is core-free, and \Cref{lem:closure} therefore identifies geometric quotient-cover classes with conjugacy classes of the subgroups in \(G\).  Since \(T\) is abelian, conjugation on its subgroups is generated by the cyclic factor, so the seven cyclic classes above are exactly the geometric Belyi-pair classes.

For automorphisms, the standard quotient-cover formula gives
\[
\Aut(D_i,t)\simeq N_G(H_i)/H_i.
\]
The cyclic stabilizer of a plane is trivial, hence \(N_G(H_i)=T\), proving the automorphism assertion.

The semilinear maps \(\kappa_k\) transport \(H\) to \(\mu_k(H)\).  Applying \(\mu_2\) and \(\mu_4\) to the seven representatives gives
\[
D_1\leftrightarrow D_2,\quad D_3\leftrightarrow D_4,\quad D_6\leftrightarrow D_7,
\]
under \(k=2\), while \(D_5\) is fixed.  The element \(k=4=-1\) fixes all seven chosen subspaces.  Thus the stabilizer of each nontrivial pair is \(\{1,4\}\), whose fixed field in \(K\) is \(\Q(\sqrt5)\); the stabilizer of \(D_5\) is all of \(\Gal(K/\Q)\), with fixed field \(\Q\).  These are therefore the exact fields of moduli.

To finish the arithmetic classification, we must descend the quotient pairs to these fields of moduli; this is not automatic because the pairs have nontrivial automorphisms.  In the six quadratic cases, \(\kappa_4\) fixes \(H_i\) and \(t\), and \(\kappa_4^2=1\); hence its restriction to \(L^{H_i}\) is a Weil descent datum for \(K/\Q(\sqrt5)\).  For \(D_5\), every \(\kappa_k\) fixes \(H_5\), the maps satisfy \(\kappa_k\kappa_h=\kappa_{kh}\), and they fix \(t\); hence they give descent for \(K/\Q\).  Thus each pair descends to its field of moduli, which is necessarily the minimal field of definition.

This proves parts (i)--(iii) of \Cref{thm:degree20main}.

For reference, the three possibilities in \eqref{eq:passport5} are
\[
\begin{array}{c|c|c}
r & g & \text{passport at }(0,1,\infty)\\ \hline
2&0&(5^4,2^6 1^8,5^4)\\
1&1&(5^4,2^8 1^4,5^4)\\
0&2&(5^4,2^{10},5^4).
\end{array}
\]
The subgroup calculation is small enough to be checked directly from the seven displayed representatives.

\subsection{Explicit equations and fixed-field generation}\label{subsec:models}

We next construct models over the minimal fields.  The point is to identify the full fixed field \(L^{H_i}\), so that the resulting equations carry the specified quotient Belyi map \(t=z^5\).  Let
\[
a=\zeta+\zeta^{-1}=\frac{\sqrt5-1}{2},\qquad d=z-1,
\]
and
\[
A(z)=\frac{z^2-az+1}{d^2},\qquad
B(z)=\frac{z^2+(1+a)z+1}{d^2}.
\]
For \(i=1,2,3,4,6,7\), choose the following two monomials in \(L^{H_i}\):
\[
\begin{array}{c|cc}
i&m_i&n_i\\ \hline
1&w_2&w_3\\
2&w_1&w_4\\
3&w_1w_2&w_3w_4\\
4&w_1w_3&w_2w_4\\
6&w_1w_2w_3&w_2w_3w_4\\
7&w_1w_2w_4&w_1w_3w_4.
\end{array}
\]
The corresponding two characters form a basis of \(H_i^\perp\subset T^\vee\), so Kummer theory gives
\begin{equation}\label{eq:fixedfieldmn}
L^{H_i}=K(z,m_i,n_i).
\end{equation}
Complex conjugation interchanges \(m_i,n_i\).  Put \(\delta=\zeta-\zeta^{-1}\), so \(\delta^2=-(a+3)\), and define
\[
U=m_i+n_i,\qquad V=\frac{m_i-n_i}{\delta}.
\]
Then \(U,V\) are fixed by \(\Gal(K/\Q(\sqrt5))\), while
\[
m_i=\frac{U+\delta V}{2},\qquad n_i=\frac{U-\delta V}{2}.
\]
Thus \eqref{eq:fixedfieldmn} becomes \(L^{H_i}=K(z,U,V)\), and the \(\Q(\sqrt5)\)-field generated by \(z,U,V\) becomes the required fixed field after base change to \(K\).

\paragraph{Proof of \Cref{thm:degree20main}, part (iv): explicit fixed-field models.}
For \(i=1,2,3,4,6,7\), the required \(\Q(\sqrt5)\)-model is the smooth projective normalization of
\begin{equation}\label{eq:models}
U^2-(a+3)V^2=2S_i(z),\qquad UV=T_i(z),\qquad t=z^5,
\end{equation}
where
\[
\begin{array}{c c c}
\toprule
i&S_i(z)&T_i(z)\\
\midrule
1&\dfrac{2z+1+a}{d}&-\dfrac{a}{d}\\[6pt]
2&\dfrac{2z-a}{d}&-\dfrac1d\\[6pt]
3&\dfrac{2z^2+z-1-a}{d^2}&-\dfrac{(1+a)z+a}{d^2}\\[6pt]
4&\dfrac{2z^2+z+a}{d^2}&\dfrac{(a-1)z-1}{d^2}\\[6pt]
6&B(z)\dfrac{2z-a}{d}&-\dfrac{B(z)}d\\[6pt]
7&A(z)\dfrac{2z+1+a}{d}&-\dfrac{aA(z)}d\\
\bottomrule
\end{array}
\]
For \(D_5\), the required \(\Q\)-model is the smooth projective normalization of
\begin{equation}\label{eq:D5}
UV(z-1)^2=z,\qquad U^2+5V^2=4+10UV,\qquad t=z^5.
\end{equation}

For \(i\ne5\), the definitions give
\[
U^2-(a+3)V^2=2(m_i^2+n_i^2),\qquad
UV=\frac{m_i^2-n_i^2}{\zeta-\zeta^{-1}}.
\]
Substituting \(w_j^2=(z-\zeta^j)/(z-1)\) and reducing by \(\Phi_5(\zeta)=0\) yields exactly the listed \(S_i,T_i\).  Since the two character vectors of \(m_i,n_i\) form a basis of \(H_i^\perp\), equation \eqref{eq:fixedfieldmn} proves that these functions generate the complete fixed field rather than a proper subfield.  This also gives a degree-four extension over \(K(z)\), as required.

For \(D_5\), \(H_5^\perp\) is generated by the characters of
\[
m=w_2w_3,\qquad n=w_1w_4,
\]
so \(L^{H_5}=K(z,m,n)\).  Put
\[
U=m+n,\qquad V=\frac{m-n}{\sqrt5}.
\]
Over \(K\), \(U,V\) recover \(m,n\).  Directly,
\[
m^2=B(z),\qquad n^2=A(z),
\]
and one obtains
\[
UV=\frac{B(z)-A(z)}{\sqrt5}=\frac{z}{(z-1)^2},
\]
as well as
\[
U^2+5V^2=2(A(z)+B(z))=4+\frac{10z}{(z-1)^2}=4+10UV.
\]
Thus \eqref{eq:D5} defines a rational form whose base change to \(K\) is \(L^{H_5}\).  In all cases the Belyi and ramification assertions follow from this fixed-field identification and the covering calculation in \Cref{subsec:quotgeom5}; no separate assertion about ramification of an unrelated affine model is being made.

Thus the displayed models have the full fixed fields \(L^{H_i}\) after the indicated scalar extension, so \(t=z^5\) is the specified quotient Belyi map rather than merely a function on an auxiliary curve.  This proves part (iv) of \Cref{thm:degree20main}.

\begin{remark}\label{rem:modelidentities}
The identities in this subsection may also be verified directly in
\(\Q(z)[\zeta_5]/(\Phi_5)\).  The proof above does not rely on such a calculation: the fixed-field description \(L^{H_i}=K(z,m_i,n_i)\) identifies the displayed equations with the required quotient Belyi pairs.
\end{remark}

\subsection{Pointed sheet transport}\label{subsec:sheet5}

\paragraph{Proof of \Cref{thm:degree20main}, part (v): pointed sheet transport.}
Use the tangential base point at \(\infty\) defined by the parameter \(u=1/t\) and the unit tangent in this coordinate.  Choose \(v=u^{1/5}\) in a Puiseux field, with the arithmetic action on coefficients fixing the formal powers of \(u\).  The embedding \(j:L\hookrightarrow\Qbar((v))\) given by
\[
z=v^{-1},\qquad w_i=\left(\frac{1-\zeta^i v}{1-v}\right)^{1/2},
\]
where each square root is expanded with constant term \(1\), defines a geometric sheet of the regular cover.  For \(\sigma\in\GQ\) with \(\chi_5(\sigma)=k\), one has \(\sigma\circ j=j\circ\kappa_k\), by the uniqueness of these expansions.  The sheet labelled \(gH\) is the restriction of \(j\circ g\) to \(L^H\).  To transport it to the conjugate model identified with \(L^{\mu_k(H)}\), apply \(\sigma\) to its values and precompose with \(\kappa_k^{-1}\).  The result is the restriction of \(j\circ\theta_k(g)\); thus the labelled transport is
\begin{equation}\label{eq:sheetbetween}
gH\longmapsto\theta_k(g)\mu_k(H),\qquad
G/H\longrightarrow G/\mu_k(H).
\end{equation}
For the seven representatives in \Cref{subsec:class5}, every stabilizing multiplier fixes the subgroup itself, so the descent datum is simply \(\kappa_k\).  On its invariant field the preceding computation therefore gives the actual arithmetic action on the tangential fibre, factoring through the multiplier stabilizer.  Compatibility with multiplication follows from \(\kappa_k\kappa_h=\kappa_{kh}\).  This proves part (v) and completes the proof of \Cref{thm:degree20main}.

For a representative requiring a nonzero cyclic transporter, the action on the descended fibre differs from the induced action on based cosets; both formulas are given in \Cref{subsec:maintheorem}.  At an arbitrary rational base point, a chosen sheet need not satisfy \(\sigma\circ j=j\circ\kappa_k\).  For instance, above \(t=2\) the quotient maps onto the fibre \(z^5=2\), on which elements fixing \(\Q(\zeta_5)\) can act nontrivially.  Hence the cyclotomic sheet formulas here are tied to the indicated tangential base point, not to all arithmetic fibres or to an intrinsic operation on unlabelled graphs.

\section{Prime-indexed Kummer--Humbert quotients}\label{sec:prime}

We now extract the general mechanism behind the degree-20 calculation and prove \Cref{thm:generalkummer}.  The geometry again separates cleanly from the arithmetic: the subgroup \(H\) determines the intermediate Kummer cover and its ramification, while the cyclotomic Galois group acts on the cyclic conjugacy class of \(H\) through the multipliers \(\mu_k\).  Core-freeness ensures that this cyclic class determines the quotient Belyi pair, and the unique transporter back to \(H\) supplies the descent cocycle.

\subsection{The regular cover and its geometry}\label{subsec:generalcover}

Let \(\ell\ge5\) be an odd prime, \(K_\ell=\Q(\zeta_\ell)\), and
\begin{equation}\label{eq:Lell}
L_\ell=K_\ell(z,w_1,\ldots,w_{\ell-1}),\qquad
w_i^2=\frac{z-\zeta_\ell^i}{z-1}.
\end{equation}
Let \(R_\ell\) be the smooth projective curve with function field \(L_\ell\), and set \(t=z^\ell\).  The Kummer classes are independent: valuation at \(z=\zeta_\ell^i\) detects the \(i\)-th class.  Hence
\[
[L_\ell:K_\ell(z)]=2^{\ell-1}.
\]
The sign-change group is
\[
T_\ell\simeq\F_2^{\ell}/\langle(1,\ldots,1)\rangle\simeq\F_2^{\ell-1}.
\]
Write \(e_1,\ldots,e_{\ell-1}\) for independent sign changes and set \(e_0=e_1+\cdots+e_{\ell-1}\).  The cover \(R_\ell\to\mathbf P^1_z\) is branched exactly over \(\mu_\ell\), with inertia element \(e_i\) over \(z=\zeta_\ell^i\).

Put \(w_0=1\) and define
\begin{equation}\label{eq:rhoell}
\rho(z)=\zeta_\ell z,\qquad
\rho(w_i)=\frac{w_{i-1}}{w_{\ell-1}},
\end{equation}
with all indices modulo \(\ell\).  Iterating gives
\[
\rho^r(w_i)=\frac{w_{i-r}}{w_{\ell-r}},
\]
so \(\rho^\ell=1\).  Let \(S\) denote conjugation by \(\rho\) on \(T_\ell\); with the above convention
\[
S(e_i)=e_{i-1}.
\]
Thus
\[
G_\ell=T_\ell\rtimes\langle\rho\rangle
\]
acts on \(L_\ell/K_\ell(t)\).  Since
\[
[L_\ell:K_\ell(t)]=\ell2^{\ell-1}=|G_\ell|,
\]
this is the full deck group.  The composite
\[
R_\ell\longrightarrow\mathbf P^1_z\overset{z^\ell}{\longrightarrow}\mathbf P^1_t
\]
is a regular Belyi cover of type \((\ell,2,\ell)\).  Interchanging the labels \(0\) and \(1\) by postcomposition with \(1-t\) gives type \((2,\ell,\ell)\); the resulting monodromy factors through the Hecke triangle group \(\Delta(2,\ell,\infty)\simeq C_2*C_\ell\).  Its quotient dessins thus fall within the combinatorial framework of finite-index Hecke subgroups in \cite{TiwariHecke}.  We retain the original target coordinate throughout the arithmetic calculations.  Riemann--Hurwitz for the elementary-2 cover gives
\begin{equation}\label{eq:covergenus}
g(R_\ell)=1+2^{\ell-3}(\ell-4).
\end{equation}
In particular \(R_5\) is the genus-five classical Humbert curve used in \Cref{sec:degree20}.

For \(k\in(\mathbf Z/\ell\mathbf Z)^\times\), define
\begin{equation}\label{eq:kappaell}
\kappa_k(\zeta_\ell)=\zeta_\ell^k,\qquad
\kappa_k(z)=z,\qquad
\kappa_k(w_i)=w_{ki}.
\end{equation}
Then
\begin{equation}\label{eq:murelations}
\mu_k(e_i)=e_{ki},\qquad
\kappa_k\rho\kappa_k^{-1}=\rho^k,
\qquad
\mu_kS^b=S^{kb}\mu_k.
\end{equation}
As before, \(\theta_k=\operatorname{Int}(\kappa_k)|_{G_\ell}\), so \(\theta_k|_{T_\ell}=\mu_k\) and \(\theta_k(\rho)=\rho^k\).

\subsection{Core-freeness, quotient geometry, and automorphisms}\label{subsec:coregeom}

For \(H\le T_\ell\),
\begin{equation}\label{eq:coreformula}
\core_{G_\ell}(H)=\bigcap_{j=0}^{\ell-1}S^j(H),
\end{equation}
the largest \(S\)-stable subspace contained in \(H\).  Thus \(H\) is core-free precisely when the regular Belyi cover \(R_\ell\to\mathbf P^1_t\) is the full normal closure of \(D_H=R_\ell/H\to\mathbf P^1_t\).

Assume \(0\ne H<T_\ell\) is core-free.  Then its cyclic shift stabilizer is trivial: if \(S^cH=H\) for \(c\ne0\), primeness of \(\ell\) implies that \(S^c\) generates \(C_\ell\), making \(H\) an \(S\)-stable nonzero subspace and hence a nontrivial normal subgroup contained in its own core.  It follows that
\begin{equation}\label{eq:normalizer}
N_{G_\ell}(H)=T_\ell,
\qquad
\Aut(D_H,t)\simeq T_\ell/H.
\end{equation}

Put
\[
q=|T_\ell/H|=2^{\ell-1-\dim H},\qquad
r(H)=\#\{i\in\mathbf Z/\ell\mathbf Z:e_i\in H\}.
\]
The quotient \(D_H\to\mathbf P^1_z\) has degree \(q\) and is branched at exactly \(\ell-r(H)\) of the roots of unity, each with inertia two.  Therefore
\begin{equation}\label{eq:generalgenus}
g(D_H)=1+\frac q4(\ell-r(H)-4),
\end{equation}
and the composite Belyi map has passport
\begin{equation}\label{eq:generalpassport}
\bigl(\ell^q,\;2^{q(\ell-r(H))/2}1^{qr(H)},\;\ell^q\bigr).
\end{equation}
These formulas exhibit explicitly which geometric data are retained by the subgroup \(H\).

\subsection{Multiplier stabilizers and descent}\label{subsec:maintheorem}

The multiplier group normalizes the cyclic shift action by \eqref{eq:murelations}, hence acts on cyclic classes of subspaces.  For a core-free \(H\ne0\), define
\begin{equation}\label{eq:AH}
A_H=\{k\in(\mathbf Z/\ell\mathbf Z)^\times:\mu_k(H)=S^b(H)\text{ for some }b\in\mathbf Z/\ell\mathbf Z\}.
\end{equation}

\begin{lemma}\label{lem:AHsubgroup}
The set \(A_H\) is a subgroup of \((\mathbf Z/\ell\mathbf Z)^\times\).  For each \(k\in A_H\) there is a unique \(b(k)\in\mathbf Z/\ell\mathbf Z\) such that
\begin{equation}\label{eq:bk}
S^{b(k)}\mu_k(H)=H,
\end{equation}
and for \(k,h\in A_H\),
\begin{equation}\label{eq:cocycleb}
b(kh)=b(k)+k b(h)\pmod\ell.
\end{equation}
\end{lemma}

\begin{proof}
The relation \(\mu_kS^b=S^{kb}\mu_k\) shows that the multipliers act on the set of \(S\)-orbits of subspaces; hence \(A_H\), being the stabilizer of one such orbit, is a subgroup.  Uniqueness in \eqref{eq:bk} follows from the trivial shift stabilizer proved above.  Finally,
\[
S^{b(k)}\mu_k\,S^{b(h)}\mu_h(H)
=S^{b(k)+k b(h)}\mu_{kh}(H)=H,
\]
and uniqueness gives \eqref{eq:cocycleb}.
\end{proof}

\begin{proof}[Proof of \Cref{thm:generalkummer}]
The maps \(\kappa_k\) in \eqref{eq:kappaell} satisfy \(\kappa_k\kappa_h=\kappa_{kh}\), fix \(t=z^\ell\), and transport \(H\) to \(\mu_k(H)\).  This proves \eqref{eq:generaltransport}.  Because \(D_H\) has a model over \(K_\ell\), elements of \(G_{K_\ell}\) fix its class.  It therefore suffices to determine the stabilizer of its geometric class inside \(\Gal(K_\ell/\Q)\).

Core-freeness makes \(R_\ell\to\mathbf P^1_t\) the normal closure of \(D_H\).  By \Cref{lem:closure}, two quotients \(D_H,D_{H'}\) are isomorphic over \(\mathbf P^1_t\) exactly when \(H,H'\) are conjugate in \(G_\ell\).  Since \(T_\ell\) is abelian and normal, conjugation of its subgroups is generated by the cyclic factor, i.e. by powers of \(S\).  Hence the stabilizer is exactly \(A_H\), proving the field-of-moduli and orbit-size formula in \eqref{eq:mainfield}.

For descent, now work only with the finite Galois extension \(K_\ell/K_\ell^{A_H}\).  For \(k\in A_H\), let \(b(k)\) be as in \Cref{lem:AHsubgroup} and set
\[
\delta_k=\rho^{b(k)}\kappa_k.
\]
Conjugation by \(\rho^{b(k)}\) carries \(\mu_k(H)\) to \(H\), so \(\delta_k\) preserves the fixed field \(L_\ell^H\), and it fixes \(t\).  Using \(\kappa_k\rho^b=\rho^{kb}\kappa_k\) and \eqref{eq:cocycleb},
\[
\delta_k\delta_h
=\rho^{b(k)+kb(h)}\kappa_{kh}
=\delta_{kh}.
\]
Thus \(\{\delta_k\}_{k\in A_H}\) is a Weil descent datum for the function field together with the function \(t\).  Passing to the unique smooth projective normalization in characteristic zero descends the Belyi pair to \(K_\ell^{A_H}\).
\end{proof}

\paragraph{Pointed part of \Cref{thm:generalkummer}.}
Use the embedding \(j:L_\ell\hookrightarrow\Qbar((v))\) of \Cref{subsec:sheet5} with \(v=u^{1/\ell}\), \(z=v^{-1}\), and square roots of constant term \(1\).  The same argument gives \(\sigma\circ j=j\circ\kappa_k\) when \(\chi_\ell(\sigma)=k\), and hence
\[
gH\longmapsto\theta_k(g)\mu_k(H)
\]
as the transport between the labelled tangential fibres.

Let \(F=K_\ell^{A_H}\), and let \(E=(L_\ell^H)^{\{\delta_k:k\in A_H\}}\) be the descended function field.  Its extension to \(K_\ell\) is \(L_\ell^H\).  The embeddings of \(E\) above the tangential base point are labelled by \(gH\) using \(j\circ g|_E\).  If \(\sigma\in G_F\) restricts to \(k\in A_H\), then \(\delta_k\) fixes \(E\) and, on \(E\),
\[
\sigma\circ j\circ g
=j\circ\kappa_k\circ g\circ\delta_k^{-1}
=j\circ\theta_k(g)\circ\rho^{-b(k)}.
\]
Consequently the arithmetic permutation on the tangential fibre of the descended model is
\begin{equation}\label{eq:arithmeticfixed}
P_k(gH)=\theta_k(g)\rho^{-b(k)}H.
\end{equation}
It is well defined because \(\rho^{b(k)}\mu_k(H)\rho^{-b(k)}=H\).  Equation \eqref{eq:cocycleb} gives \(P_kP_h=P_{kh}\), since the right translation in the composite is \(\rho^{-k b(h)-b(k)}\).  This is an action of \(A_H\), pulled back along \(G_F\twoheadrightarrow A_H\).

On the other hand, conjugation by \(\delta_k\) induces an automorphism of \(G_\ell\) preserving \(H\), and gives the based coset permutation
\begin{equation}\label{eq:sheetfixed}
Q_k(gH)=\rho^{b(k)}\theta_k(g)\rho^{-b(k)}H.
\end{equation}
The cocycle also gives \(Q_kQ_h=Q_{kh}\).  This action fixes the distinguished coset \(H\), whereas \(P_k(H)=\rho^{-b(k)}H\).  In fact \(Q_k\) is obtained from \(P_k\) by left multiplication by \(\rho^{b(k)}\), i.e. by re-pointing.  They agree when \(b(k)=0\), as for the stabilizers of the chosen degree-20 representatives.  This completes the pointed assertion of \Cref{thm:generalkummer}.

\subsection{The rank-two computation for \texorpdfstring{$\ell=7$}{ell=7}}\label{subsec:l7}

To apply \Cref{thm:generalkummer} to all two-planes, it remains only to check core-freeness.

\begin{lemma}\label{lem:l7corefree}
Every two-dimensional subspace of \(T_7\simeq\F_2^6\) is core-free in \(G_7\).
\end{lemma}

\begin{proof}
The \(C_7\)-action on \(T_7\) has characteristic polynomial \(\Phi_7(x)\), and over \(\F_2\)
\[
\Phi_7(x)=(x^3+x+1)(x^3+x^2+1).
\]
Hence every nonzero \(C_7\)-stable subspace has dimension at least three.  A two-plane cannot contain a nonzero stable subspace, so its core, which by \eqref{eq:coreformula} is the largest stable subspace contained in it, is zero.
\end{proof}

\begin{proposition}[Rank-two \(\ell=7\) arithmetic]\label{prop:l7}
The \(\binom62_2=651\) two-dimensional subspaces of \(T_7\) form 93 cyclic \(C_7\)-classes.  The distribution of multiplier stabilizer orders is
\[
\begin{array}{c|cccc}
|A_H|&6&3&2&1\\ \hline
\#\text{ cyclic classes}&2&4&33&54.
\end{array}
\]
Consequently the Galois-orbit counts by exact field of moduli and definition are
\[
\begin{array}{c|cccc}
\text{field}&\Q&\Q(\sqrt{-7})&\Q(\zeta_7+\zeta_7^{-1})&\Q(\zeta_7)\\ \hline
\#\text{ Galois orbits}&2&2&11&9.
\end{array}
\]
Geometrically, among the 93 cyclic classes there are 3 with \((r,g)=(2,5)\), 25 with \((r,g)=(1,9)\), and 65 with \((r,g)=(0,13)\).
\end{proposition}

\begin{proof}
The Gaussian binomial coefficient gives 651 two-planes.  By \Cref{lem:l7corefree}, none is stable under a nontrivial cyclic shift; hence every \(C_7\)-orbit has size seven and there are \(651/7=93\) cyclic classes.  To compute the stabilizers, represent each two-plane by the unordered triple \(\{a,b,a+b\}\) of its nonzero vectors in \(\F_2^6\), where \(a,b\) range over distinct nonzero vectors. Identify triples differing by one of the seven powers of \(S\). For each of the resulting cyclic classes, count the multipliers \(k\in(\mathbf Z/7\mathbf Z)^\times\) for which \(\mu_k(H)=S^j(H)\) for some \(0\le j<7\).  The resulting distribution is \(2,4,33,54\) for stabilizer orders \(6,3,2,1\).  Since a multiplier orbit has length \(6/|A_H|\), division yields \(2,2,11,9\) Galois orbits.  The corresponding fixed fields are respectively \(\Q\), the quadratic subfield \(\Q(\sqrt{-7})\), the real cubic subfield, and \(K_7\).  Counting the inertia elements lying in each representative gives the stated \((r,g)\)-distribution via \eqref{eq:generalgenus}.
\end{proof}

\section{Scope and further problems}\label{sec:future}

The results above answer the orbit problem explicitly for the Kummer--Humbert quotients: the Galois orbit is the multiplier orbit of the cyclic class of \(H\), and the exact field is \(K_\ell^{A_H}\).  They also answer the pointed-fibre problem after the Kummer presentation and labelling data are fixed.  They do not identify an intrinsic graph operation independent of these choices.

\medskip From the viewpoint of \(\GQ\), the first two directions below would still concern explicit realizations of abelian, cyclotomic quotients as long as the relevant dessins remain defined over \(\Qab\).  The third direction is qualitatively different: retaining the finite image of the Ihara correction offers a possible route beyond the cyclotomic quotient and toward detecting elements in the kernel of the cyclotomic character.

\medskip \paragraph{\bf Intrinsic tree surgery.}
The degree-7 test suggests searching for families in which a Galois involution is represented by a local operation on a plane tree.  What is missing is an intrinsically defined surgery \(S\) and a family \(D_m\) for which \(D_m^\tau\simeq S(D_m)\) can be proved without first enumerating each passport.

\medskip \paragraph{\bf A nonregular generalized-Paley comparison.}
The degree-11 quotient mentioned in \Cref{subsec:paley} would provide a useful affine comparison to the Kummer family.  Its finite permutation data are available, but an explicit Belyi model and a complete arithmetic identification remain to be constructed.

\medskip \paragraph{\bf Effective finite Ihara correction and the nonabelian kernel.}
The quotient theorems proved here concern orbit representations that factor through the cyclotomic character.  To pass beyond this abelian layer one must retain the correction \(f_\sigma\) in the Ihara--Deligne action \eqref{eq:ihara}.  \Cref{crit:finitecorrection} is a precise finite test once the image of \(f_\sigma\) is known; what is missing is an effective procedure for computing that image, or at least its conjugacy effect, in a prescribed finite quotient of \(\Fhat\).  A particularly informative goal would be to compute different induced outer actions for elements \(\sigma,\tau\in\GQ\) with \(\chi(\sigma)=\chi(\tau)\) on a specified Galois-stable finite quotient of \(\Fhat\), for instance a characteristic quotient.  Equivalently, one seeks an explicit nontrivial outer action of an element of \(\ker\chi=G_{\Qab}\) on such a quotient.  Faithfulness supplies the general motivation, not the desired explicit calculation.  The issue is to control the inner-conjugacy ambiguity and to obtain arithmetic information beyond the known cyclotomic action; detecting this kernel on an ordinary rational fibre alone, as in elementary Kummer theory, would not suffice.  Finite Grothendieck--Teichm\"uller methods such as \cite{Guillot} provide a natural framework in which to search for this phenomenon.

\medskip \paragraph{\bf Intrinsic versus pointed fibre actions.}
The pointed transport in \Cref{thm:degree20main,thm:generalkummer} is necessarily presentation-dependent.  A groupoid or functorial formulation of transport between pointed fibres may be more intrinsic than a forced permutation of a single unlabelled dessin.  Developing that viewpoint is conceptually separate from the arithmetic classification proved here.

\section*{AI-Declaration}
The initial mathematical question was suggested by the first author in early 2022. ChatGPT (OpenAI) was used to assist with the research, including the exploration of mathematical approaches, the development and refinement of arguments, finite computations, literature research, and the drafting and revision of the manuscript. Responsibility for the mathematical content remains with the authors.

\end{document}